\documentclass[11pt]{amsart}
\usepackage[margin=1.1in]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{booktabs}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,calc}
\usepackage[hidelinks]{hyperref}

\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{definition}

\theoremstyle{remark}
\newtheorem*{remark}{Remark}

\newcommand{\Nout}{N^{+}}
\newcommand{\Nin}{N^{-}}
\newcommand{\dout}{d^{+}}
\newcommand{\din}{d^{-}}

\title[Sparse digraphs pack with themselves]{Every digraph of large order $n$ with at most $2n-4$ arcs packs with itself}
\author{Vamshi Jandhyala}
\date{Preprint v1, 22 December 2026}

\begin{document}

\begin{abstract}
A digraph $D$ on $n$ vertices packs with itself if some permutation $\sigma$ of its vertices carries no arc of $D$
onto an arc of $D$. Let $f_D(n)$ be the largest $m$ such that every loopless digraph of order $n$ with at most $m$
arcs (opposite arcs allowed) packs with itself. It is known that $f_D(n)\le 2n-4$ and, by G\"orlich and \.Zak, that
$f_D(n)=2n-o(n)$. We prove that $f_D(n)=2n-4$ for every $n\ge N$, where $N=2^{20\cdot 10^{2100}}$. This confirms,
for all large $n$, the conjecture stated by \.Zak (his Conjecture~13, attributed to Benhocine and Wojda). The proof
prescribes the images of a bounded number of high-degree vertices by hand and completes the permutation with the
lopsided local lemma for random bijections; the work lies in the configurations where one vertex sees almost all
others in one direction. We also report an exhaustive computation showing $f_D(n)=2n-4$ for $4\le n\le 9$; for
$7\le n\le 9$ we know of no earlier proof.
\end{abstract}

\maketitle

\section{Introduction}

Given a sparse digraph, can its vertices be permuted so that no arc lands on an arc? Equivalently, can two copies
of the digraph be placed in the complete digraph without sharing an arc? For graphs the answer is governed by a
sharp edge count: every graph of order $n$ with at most $n-2$ edges can be placed in its own complement. This
paper finds the sharp count for digraphs, $2n-4$ arcs, for all large $n$, confirming a conjecture recorded by
\.Zak.

All digraphs here are loopless and have no repeated arcs, but a pair of opposite arcs $u\to v$, $v\to u$ (a
\emph{double}) is allowed. For a digraph $D=(V,A)$ and a permutation $\sigma$ of $V$ write
$\sigma(u,v)=(\sigma(u),\sigma(v))$. We say $\sigma$ \emph{packs} $D$ if $\sigma(a)\notin A$ for every $a\in A$,
and that $D$ \emph{packs with itself} (is \emph{self-packable}) if such a $\sigma$ exists. Let $f_D(n)$ be the
largest $m$ such that every digraph of order $n$ with at most $m$ arcs packs with itself.

For example, take five vertices $a,h,b,\ell_1,\ell_2$ and the six arcs $a\to h$, $h\to b$, $h\leftrightarrow\ell_1$,
$h\leftrightarrow\ell_2$ (Figure~\ref{fig:example}, without the dashed arc). Swapping $h$ and $b$ packs it: the arc
$a\to h$ goes to $a\to b$, the arc $h\to b$ to $b\to h$, and the doubles at $h$ to doubles at $b$, none of
which is an arc. Add the dashed arc $a\to b$, making seven arcs, and no permutation works any more; Lemma~\ref{lem:sharp}
proves this for every $n\ge 4$. So $f_D(5)\le 6=2\cdot5-4$, and Theorem~\ref{thm:census} below shows equality.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[>={Stealth[length=2.2mm]},v/.style={circle,draw,fill=white,inner sep=1.6pt,minimum size=5mm}]
\node[v] (h) at (0,0) {$h$};
\node[v] (a) at (-2.2,-1.2) {$a$};
\node[v] (b) at (2.2,-1.2) {$b$};
\node[v] (l1) at (-1,1.5) {$\ell_1$};
\node[v] (l2) at (1,1.5) {$\ell_2$};
\draw[->] (a) -- (h);
\draw[->] (h) -- (b);
\draw[->,dashed] (a) -- (b);
\draw[->] (h) to[bend left=12] (l1); \draw[->] (l1) to[bend left=12] (h);
\draw[->] (h) to[bend left=12] (l2); \draw[->] (l2) to[bend left=12] (h);
\end{tikzpicture}
\caption{Without the dashed arc: six arcs, and swapping $h$ and $b$ packs the digraph. With it: seven arcs, the
case $n=5$ of Lemma~\ref{lem:sharp}, and no permutation packs it.}\label{fig:example}
\end{figure}

For undirected graphs the analogous threshold is classical: every graph of order $n$ with at most $n-2$ edges packs
with itself (Burns and Schuster~\cite{BS}; Sauer and Spencer~\cite{SS}), and $n-2$ cannot be raised.

For digraphs the question was first studied through self-complementary digraphs. If $D$ is contained in a
self-complementary digraph $S$ of the same order and $\sigma$ carries $S$ onto its complement, then $\sigma$ packs
$D$; so \emph{completion} to a self-complementary digraph is stronger than packing. Benhocine and Wojda~\cite{BW}
proved that every digraph of order $n\ge 3$ with at most $n$ arcs is completable, and conjectured the same up to $2n-3$
arcs apart from one exceptional family of even order. Zhang and Wei~\cite{ZW} (as reported in~\cite{DDSWY}) found exceptions of order $4$ and
proved completability up to $n+1$ arcs apart from finitely many digraphs of small order; in particular it holds for
every order $n\ge 5$. Wo\'zniak~\cite[Conjecture~5.25]{Wo} conjectured that every digraph of order $n$ with at most
$2n-4$ arcs is completable, and reported an announced proof of completability up to $3(n-2)/2$
arcs~\cite[Theorem~5.26]{Wo}. Dai, Deng, Shi, Wu and Yang~\cite{DDSWY} showed recently that they do not: five
digraphs of order $6$ with $8$ arcs are not completable, although each of them packs with itself.

For packing itself, $2n-4$ cannot be raised (Lemma~\ref{lem:sharp} gives an example), and G\"orlich and \.Zak
proved~\cite{GZ10} that every digraph of order $n$ with at most
$2n-10n^{2/3}-7$ arcs packs, so $f_D(n)=2n-o(n)$. \.Zak~\cite[Conjecture~13]{Z14}, attributing it to~\cite{BW},
conjectured that $f_D(n)\ge 2n-4$, and proved it~\cite[Corollary~15]{Z14} for digraphs with at least
$\Delta^*+14n^{2/3}+16$ pairs of opposite arcs, where $\Delta^*$ is the largest number of distinct neighbours of a
vertex. The question was also asked on MathOverflow~\cite{MO} in 2017, in the equivalent form of the smallest set
of ordered pairs that meets its image under every permutation, and on Mathematics Stack Exchange~\cite{MSE} in
2024; neither has an answer settling it. In a comment on~\cite{MO} the asker reports a computer check up to $n=12$,
without code or data. For two different digraphs of order $n$ a total of at most $2n-2$ arcs guarantees a packing, and this is
sharp; Wojda's conjecture on how the two sizes may trade off was advanced by Cisi\'nski and
\.Zak~\cite{CZ}, who have since announced a full solution~\cite{CZ2}. Self-packing asks instead for a packing
of $D$ with a copy of itself.
Fixed-point-free embeddings of digraphs of small size were studied by G\"orlich, Pil\'sniak,
Wo\'zniak and Zio\l{}o~\cite{GPWZ}.

\begin{theorem}\label{thm:main}
Let $N=J^{20}$ with $J=2^{10^{2100}}$. For every $n\ge N$, every digraph of order $n$ with at most $2n-4$ arcs packs
with itself. Consequently $f_D(n)=2n-4$ for $n\ge N$.
\end{theorem}

The constant is far from optimal and comes from a harmonic-sum gap argument (Lemma~\ref{lem:gap}). For small
orders an exhaustive computation gives the same value.

\begin{theorem}\label{thm:census}
$f_D(n)=2n-4$ for $4\le n\le 9$.
\end{theorem}

For $n\le 6$ Theorem~\ref{thm:census} also follows from the literature: at $n=4$ and $n=5$ the bound $2n-4$ is at
most $n+1$, so~\cite{BW} and~\cite{ZW} give completability, and at $n=6$ every digraph with $8$ arcs is completable
or is one of the five digraphs shown to pack in~\cite{DDSWY}. For $7\le n\le 9$ we know of no earlier proof (the
unsupported report on~\cite{MO} mentioned above aside). The question is
therefore open only for $10\le n<N$. Section~\ref{sec:sharp} gives the sharpness example,
Section~\ref{sec:tools} the tools, Sections~\ref{sec:case1}--\ref{sec:case3} the three cases of the proof of
Theorem~\ref{thm:main}, and Section~\ref{sec:census} the computation.

\subsection*{Strategy}
A uniformly random permutation fails only because of high-degree vertices: an arc at a vertex of small degree is
hit with small probability, and the lopsided local lemma for random bijections turns this into a packing as long
as every vertex sees only a small fraction of the others (Lemma~\ref{lem:complete}). So we choose a bounded number
of \emph{hubs} by a degree gap (Lemma~\ref{lem:gap}), place them by hand next to carefully chosen low-degree
vertices, settle the few vertices that this placement constrains heavily (Lemma~\ref{lem:settle}), and complete
at random. The hand placement is where the work lies. It goes through directly when no vertex sees almost all others in one
direction (Case~I, Section~\ref{sec:case1}). The hard digraphs are near-stars, as the example above suggests: with
$2n-4$ arcs a vertex can send to or receive from almost every other vertex, and then the few remaining arcs must be
dodged exactly. Cases~II and~III treat one or two such centres by counting the budget of $2n-4$ arcs precisely.

\subsection*{Conventions}
Fix $D=(V,A)$ with $|V|=n\ge N$ and $|A|\le 2n-4$; only this upper bound on $|A|$ is used. The \emph{degree} $d(v)=\dout(v)+\din(v)$ counts arcs. Neighbourhoods without a sign
ignore direction; $\Nout(v)$, $\Nin(v)$ are the out- and in-neighbourhoods. Reversing every arc preserves both the
hypothesis and the conclusion, and so does replacing $\sigma$ by $\sigma^{-1}$; we use both symmetries freely.
We build $\sigma$ in pieces, fixing it first on a few vertices and then extending it, so we need language for a
permutation defined on part of $V$. A \emph{partial assignment} is a bijection $\pi$ from a set of \emph{assigned rows} $V_0\subseteq V$ onto a set of
\emph{assigned columns} $V_0'\subseteq V$. A \emph{conflict} of $\pi$ is an arc $(u,v)$ with $u,v\in V_0$ and
$(\pi u,\pi v)\in A$. Rectangles $X\times Y$ are sets of ordered pairs (row, column).

\section{The upper bound}\label{sec:sharp}

We give an example showing $f_D(n)\le 2n-4$, with its proof. Since a
digraph contained in a self-complementary digraph of its order packs with itself, the example also shows that the
$2n-3$ completion statement of~\cite{BW} fails for every odd $n\ge 5$, where its exceptional family does not
occur.

\begin{lemma}\label{lem:sharp}
For $n\ge 4$ let $D$ have vertices $a,h,b$ and a set $L$ of $n-3$ further vertices, with arcs $a\to h$, $h\to b$,
$a\to b$ and a double between $h$ and every vertex of $L$. Then $D$ has $2n-3$ arcs and does not pack with itself.
\end{lemma}

\begin{proof}
Let $\sigma$ be any permutation and $x=\sigma(h)$. Suppose $x$ lies on a double $x\leftrightarrow y$ and let
$w=\sigma^{-1}(y)\ne h$. Every vertex other than $h$ is adjacent to $h$. If $w\in L$ the double $h\leftrightarrow w$
is carried onto $x\leftrightarrow y$; if $w=a$ the arc $a\to h$ is carried onto $y\to x$; if $w=b$ the arc $h\to b$
is carried onto $x\to y$. So $x$ lies on no double, which forces $x\in\{a,b\}$. If $x=a$, the $n-2$ out-neighbours
of $h$ are carried into $V\setminus\{a\}$, a set of size $n-1$, so they meet $\Nout(a)=\{h,b\}$ and some arc
$h\to v$ is carried onto an arc. The case $x=b$ is the same with in-neighbourhoods and $\Nin(b)=\{a,h\}$.
\end{proof}

\section{Tools}\label{sec:tools}

\subsection{Constants}
Put $J=2^{10^{2100}}$, $M=10^{400}$, $N=J^{20}$, and assume $n\ge N$. The only property of $N$ we use, besides its
size relative to the fixed constants $10^{-c}$, is that $J^{3}M^{3}\le 10^{-2000}n$.

\subsection{Completion}
\begin{lemma}[completion]\label{lem:complete}
Let $R,C\subseteq V$ with $|R|=|C|$, partitioned as $R=R_1\cup\dots\cup R_s$ and $C=C_1\cup\dots\cup C_s$ with
$|R_i|=|C_i|\ge rn$. Let $\Phi\subseteq R\times C$ be a set of forbidden cells, each row and each column lying in at
most $fn$ of them. Let $D_R$, $D_C$ be the digraphs induced by $D$ on $R$ and on $C$, each of maximum degree at
most $dn$. If $rn\ge 10$ and
\[
  \frac{2f}{r}+\frac{8d}{r^{2}}<\frac1{10},
\]
then there is a bijection $\pi:R\to C$ with $\pi(R_i)=C_i$ for all $i$, avoiding $\Phi$, and carrying no arc of
$D_R$ onto an arc of $D_C$.
\end{lemma}

\begin{proof}
Choose independent uniform bijections $R_i\to C_i$. The bad events are: $\pi(x)=y$ for a forbidden cell $(x,y)$
with $x,y$ in corresponding parts; and $\pi(u)=u',\pi(v)=v'$ for an arc $(u,v)$ of $D_R$ and an arc $(u',v')$ of
$D_C$ whose parts are compatible. Each is a \emph{canonical event} prescribing at most two cells. The graph
joining two canonical events whose prescriptions share a row or a column is a negative dependency graph: Lu and
Sz\'ekely~\cite{LS} proved this for one uniform random bijection, and Kam\v{c}ev, Sudakov and
Volec~\cite[Theorem~2.2]{KSV} for a product of independent uniform random bijections, which is our setting. So the
lopsided local lemma applies to it. A cell event
has probability at most $1/(rn)$ and an arc event at most $1/(rn(rn-1))\le 2/(rn)^2$. Fix a row $v$. The cell events
at $v$ contribute at most $fn/(rn)$ to the sum of probabilities, and the arc events using an arc at $v$ at most
$dn\cdot 2n\cdot 2/(rn)^2$, since $D_C$ has at most $2n$ arcs. Doubling, the sum of $2\Pr(F)$ over events $F$ at $v$
is at most $2f/r+8d/r^2<1/10$, and the same holds for a column. An event prescribes at most four vertices, so for
each event $E$ the sum of $2\Pr(F)$ over its neighbours is below $4/10$, whence $\prod_{F\sim E}(1-2\Pr F)\ge 0.6$.
With $x_E=2\Pr(E)$ the local lemma condition $\Pr(E)\le x_E\prod_{F\sim E}(1-x_F)$ holds, and with positive
probability no bad event occurs.
\end{proof}

\subsection{Hubs}
\begin{lemma}[degree gap]\label{lem:gap}
Let $G$ be a digraph on at most $n$ vertices with at most $2n$ arcs, with degrees $d_1\ge d_2\ge\cdots$, padded
with $d_i=0$ for $i>|V(G)|$. There is $j$ with $1\le j\le J$ and $d_{j+1}\le \beta_j:=10^{-2000}n/j$.
\end{lemma}

\begin{proof}
Otherwise $\sum_{j=1}^{J}d_{j+1}>10^{-2000}n\sum_{j\le J}1/j>10^{-2000}n\ln J>4n$, which exceeds the degree sum.
\end{proof}

The $j$ vertices of largest degree are the \emph{hubs} of $G$ (all vertices, if $|V(G)|\le j$); write
$\beta=\beta_j$. Every non-hub has degree at most $\beta$ in $G$, and $j\beta\le 10^{-2000}n$. Hence a set of at
most $100(j+1)(M+1)$ non-hubs has at most $200(M+1)\cdot 10^{-2000}n<10^{-1500}n$ neighbours in $G$. (Hubs may
have linear degree, and the estimate is applied only to non-hubs.)

\subsection{Forbidden cells and settling}
Let $\pi$ be a conflict-free partial assignment. An assigned pair $a\mapsto b$ forces, for any extension, that
$\sigma(\Nout(a))\cap\Nout(b)=\varnothing$ and $\sigma(\Nin(a))\cap\Nin(b)=\varnothing$, that is, it forbids the
rectangles $\Nout(a)\times\Nout(b)$ and $\Nin(a)\times\Nin(b)$ restricted to unassigned rows and columns. Every arc
with exactly one assigned end is accounted for in this way; arcs with no assigned end are handled by
Lemma~\ref{lem:complete}. Cells forbidden by $\pi$ stay forbidden for every extension of $\pi$; the lemma below
bounds only the cells that an extension adds. It uses no notion of heaviness: the sets to be settled are named in
each application, whether or not their rows and columns carry many forbidden cells, and large rectangles forbidden
by $\pi$ itself may remain in place.

\begin{lemma}[settling]\label{lem:settle}
Let $\pi$ be a conflict-free partial assignment. Let $X$ be a set of unassigned rows and $X'$ a set of unassigned
columns with $|X|+|X'|\le s$, every vertex of $X\cup X'$ having degree at most $\Delta_0$ in $D$. Let $\alpha>0$ and
suppose that each $x\in X$ has at least $\alpha n$ unassigned columns $y$ with $(x,y)$ not forbidden by $\pi$, and
each $x'\in X'$ at least $\alpha n$ unassigned rows $y$ with $(y,x')$ not forbidden by $\pi$. If
\begin{equation}\label{eq:settle}
  4n/M+s(\Delta_0+M+2)<\alpha n ,
\end{equation}
that is, if the choices a vertex of $X\cup X'$ must avoid are fewer than the choices it is allowed, then $\pi$ extends to a
conflict-free partial assignment $\pi'$ whose domain contains $X$ and whose range contains
$X'$, such that every row and column left unassigned by $\pi'$ lies in at most $s(\Delta_0+M)$ cells forbidden by
$\pi'$ but not by $\pi$. If the unassigned rows and columns of $\pi$ form the same set, $X=X'$, and $(x,y)$ is
forbidden by $\pi$ exactly when $(y,x)$ is, the extension can be taken to consist of transpositions
$x\leftrightarrow y$.
\end{lemma}

\begin{proof}
Treat the members of $X$ and of $X'$ one at a time. For $x\in X$ choose a \emph{partner} column $y$ such that
$(x,y)$ is not forbidden by $\pi$, $y$ is unassigned, $y$ has degree at most $M$, $y\notin X\cup X'$, $y$ is not
adjacent to any vertex of $X\cup X'$, and $y$ is neither equal nor adjacent to an earlier partner; set
$\pi'(x)=y$. For $x'\in X'$ choose a partner row $r$ in the same way, with $(r,x')$ not forbidden by $\pi$, and set
$\pi'(r)=x'$. The vertices of degree above $M$ number at most $4n/M$, since the degree sum is at most $4n$;
$X\cup X'$ and its neighbours number at most $s(\Delta_0+1)$; earlier partners and their neighbours at most
$s(M+1)$. By~\eqref{eq:settle} a partner always exists.

The extension is conflict-free. An arc between a new row and an old row $a$ goes to a pair consisting of the new
row's image and $\pi(a)$; for the new row $x$ this pair is an arc only if $(x,\pi'(x))$ is forbidden by $\pi$,
which was excluded, and the same holds for a partner row $r$. Two new rows are nonadjacent unless both lie in $X$,
because partners are adjacent neither to each other nor to $X\cup X'$; and for $x_1,x_2\in X$ the images are two
partners, which are nonadjacent. A new pair $x\mapsto y$ forbids $\Nout(x)\times\Nout(y)$ and
$\Nin(x)\times\Nin(y)$, so a row gains at most $d(y)\le M$ cells from it and a column at most $d(x)\le\Delta_0$; a
pair $r\mapsto x'$ gives a row at most $\Delta_0$ new cells and a column at most $M$. There are at most $s$ new
pairs, which gives the bound $s(\Delta_0+M)$.

In the symmetric case choose one partner $y$ for each $x\in X$ by the same rules and set $\pi'(x)=y$,
$\pi'(y)=x$. The pair $(y,x)$ is not forbidden since $(x,y)$ is not, so the argument above applies to both rows $x$
and $y$; $x$ and $y$ are nonadjacent; and two adjacent new rows both lie in $X$, so their images are two
nonadjacent partners. Each transposition adds at most $\Delta_0+M$ cells to a row or column, and there are at
most $s/2$ of them.
\end{proof}

We use Lemma~\ref{lem:settle} in two regimes. (a) The sets $X$, $X'$ consist of at most $s=20(j+1)(M+1)$ non-hubs
of degree at most $\Delta_0=2\beta$, for the hubs of $D$ or of $D$ minus at most four vertices, and $\alpha=10^{-301}$.
Then $s(\Delta_0+M+2)\le 80(M+1)\cdot 10^{-2000}n+40J(M+1)(M+2)<10^{-1500}n$, so~\eqref{eq:settle} holds and every
row and column gains fewer than $10^{-1500}n$ forbidden cells. (b) $|X|+|X'|\le 12$, $\Delta_0\le 2\cdot
10^{-200}n$ and $\alpha=10^{-62}$; then~\eqref{eq:settle} holds and every row and column gains at most
$10^{-198}n$ forbidden cells.

We call a set of vertices \emph{plentiful} if it has at least $4j+10$ members. In a pool of at least $10^{-301}n$
non-hubs a greedy choice yields $2j+4$ members of degree at most $M$ with pairwise disjoint closed neighbourhoods in
$D-H$: excluding degrees above $M$ costs at most $4n/M$, and each choice excludes at most $(M+1)(\beta+1)$ further
vertices, in total at most $(2j+4)(M+1)(\beta+1)\le 6(M+1)(10^{-2000}n+J)$.

\section{Case I: no nearly full directed neighbourhood}\label{sec:case1}

In this section every vertex misses at least $10^{-60}n$ out-neighbours and at least $10^{-60}n$ in-neighbours. A
vertex is \emph{close} if it has fewer than $10^{-220}n$ non-neighbours. Choose hubs $H$ by Lemma~\ref{lem:gap}
applied to $D$; close vertices have degree above $\beta$ and so are hubs. Let $R=D-H$. For $v\notin H$ its \emph{hub
incidences} are the arcs between $v$ and $H$, and its residual degree is its degree in $R$.

\subsection{Hub frames}
A \emph{frame} assigns to each hub $i$ two non-hubs $x_i,y_i$ of degree at most $M$, all $2j$ distinct with pairwise
disjoint closed neighbourhoods in $R$, and sets $\sigma(i)=x_i$, $\sigma(y_i)=i$ (Figure~\ref{fig:frame}). The hub,
whose neighbourhood may be huge, is sent to a vertex with almost no neighbours, so the arcs at $i$ cannot collide
with arcs at $x_i$ except through the few neighbours of $x_i$; those neighbours are then placed one by one.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[>={Stealth[length=2.2mm]},v/.style={circle,draw,fill=white,inner sep=1.4pt,minimum size=6mm}]
\node[v] (yi) at (0,0) {$y_i$};
\node[v] (i) at (3.2,0) {$i$};
\node[v] (xi) at (6.4,0) {$x_i$};
\draw[->,thick,blue] (yi) to[bend left=25] node[above]{$\sigma$} (i);
\draw[->,thick,blue] (i) to[bend left=25] node[above]{$\sigma$} (xi);
\draw[rounded corners] (1.6,-2.6) rectangle (4.8,-1.0);
\node[align=center,font=\small] at (3.2,-1.85) {$N(i)$\\ up to linear size};
\foreach \x in {2.0,2.6,3.2,3.8,4.4} {\draw (i) -- (\x,-1.0);}
\node[v,minimum size=4mm] (w1) at (6.0,-1.6) {}; \node[v,minimum size=4mm] (w2) at (6.8,-1.6) {};
\draw (xi) -- (w1); \draw (xi) -- (w2);
\node[right] at (7.1,-1.6) {$N(x_i)$: at most $M$};
\draw[->,dashed,red] (w1) to[bend left=20] (4.9,-2.2);
\node[red,align=center,font=\footnotesize] at (6.4,-2.75) {preimage must avoid\\ the matching part of $N(i)$};
\node[v,minimum size=4mm] (u1) at (0,-1.6) {};
\draw (yi) -- (u1); \node[left] at (-0.3,-1.6) {$N(y_i)$};
\end{tikzpicture}
\caption{A hub frame (Lemma~\ref{lem:frame}). The hub $i$ goes to a low-degree vertex $x_i$ and receives a
low-degree vertex $y_i$. Only the few neighbours of $x_i$ and $y_i$ become heavily constrained (red): an arc
$i\to w$ goes to $x_i\to\sigma(w)$, so $\sigma(w)$ must avoid $\Nout(x_i)$, and dually. Lemma~\ref{lem:settle}
places them, and Lemma~\ref{lem:complete} completes the permutation at random.}\label{fig:frame}
\end{figure}

\begin{lemma}\label{lem:frame}
A frame extends to a packing of $D$ if
\begin{enumerate}
\item there are no hubs $i,k$ with $i\to y_k$ and $x_i\to k$, nor with $y_k\to i$ and $k\to x_i$; and
\item whenever $x_i$ or $y_i$ has a residual out-neighbour (in-neighbour, double neighbour), hub $i$ has at least
$10^{-300}n$ non-out-neighbours (non-in-neighbours, non-neighbours).
\end{enumerate}
\end{lemma}

\begin{proof}
Assigned rows are $H\cup\{y_i\}$, assigned columns $H\cup\{x_i\}$. An arc between hubs $i,k$ goes to the pair
$x_i,x_k$, which is nonadjacent; there are no arcs between distinct $y$'s; and an arc between $i$ and $y_k$ goes to a
pair $\{x_i,k\}$ with the same orientation pattern, which condition (1) says is not an arc. So the frame is
conflict-free. The pair $i\mapsto x_i$ forbids $\Nout(i)\times\Nout(x_i)$ and $\Nin(i)\times\Nin(x_i)$, so the
columns in $N_R(x_i)$ need preimages avoiding the corresponding neighbourhood of $i$; likewise the rows in
$N_R(y_i)$ need images avoiding a neighbourhood of $i$. Let $X'=\bigcup_i N_R(x_i)$ and $X=\bigcup_i N_R(y_i)$, so
$|X|+|X'|\le 2jM$, all non-hubs. Since the closed neighbourhoods are disjoint, a column $w\in N_R(x_i)$ is otherwise
constrained only by pairs $y_k\mapsto k$ with $w$ adjacent to $k$, each forbidding at most $d(y_k)\le M$ rows. By
(2) it therefore has at least $10^{-300}n-3j-2jM\ge 10^{-301}n$ allowed unassigned rows, and dually for $X$. A row outside
$X$ is adjacent to no $y_k$, so it is constrained only by pairs $k\mapsto x_k$ with the row adjacent to $k$, and lies
in at most $jM$ forbidden cells; dually a column outside $X'$ lies in at most $jM$ forbidden cells. Settle $X$
and $X'$ by Lemma~\ref{lem:settle} in regime (a); afterwards every unassigned row and column lies in at most
$2jM+10^{-1500}n$ forbidden cells. Lemma~\ref{lem:complete} with one part, $r\ge 1/2$, $f\le 10^{-1000}$ and
$d\le 10^{-2000}$ finishes.
\end{proof}

Condition (1) holds whenever all the hub incidences of all chosen vertices point the same way (all into the chosen
vertex, or all out of it): a violation needs $x_i\to k$ together with $i\to y_k$, or $k\to x_i$ together with
$y_k\to i$. Condition (2) holds automatically in Case I except for residual doubles at close hubs.

A vertex of \emph{type} $(a,b)$ is a non-hub whose only arcs are $a\to v\to b$ with $a,b\in H$ ($a=b$ allowed). For
such chosen vertices condition (2) is void, and condition (1) reads: no $x_i$ of type $(p,q)$ and $y_k$ of type
$(s,t)$ with $(i=s,\ k=q)$ or $(i=t,\ k=p)$.

\begin{lemma}\label{lem:twotypes}
If there are plentiful vertices of types $(a,b)$ and $(c,d)$ with $a\ne c$ and $b\ne d$, a frame satisfying
Lemma~\ref{lem:frame} exists.
\end{lemma}

\begin{proof}
A violation of (1) needs both $i$ and $k$ to be endpoints of the two types, so hubs outside $\{a,b,c,d\}$ may be
given either type. For the at most four endpoint hubs an exhaustive check over all type choices for the $x$'s and
the $y$'s, and over all $a,b,c,d\in\{0,1,2,3\}$ with $a\ne c$, $b\ne d$, finds a valid choice every time (program
\texttt{indep\_finite.py}, part A; it reports no failure, and fails 112 times when the hypothesis $a\ne c$, $b\ne d$
is dropped).
\end{proof}

\subsection{Cost}
Give each non-hub cost equal to its number of hub incidences plus half its residual degree. The total cost is at
most $|A|\le 2n-4$ over $n-j$ vertices, so the total excess over $2$ is at most $2j-4$ plus the total deficit. Costs
are half-integers; hence if fewer than $\varepsilon n$ non-hubs have cost below $2$, then at most $4\varepsilon n+4j$
have cost above $2$, of total cost at most $10\varepsilon n+10j$. A vertex of cost below $2$ has at most one hub
incidence.

\subsection{No close vertex}
If at least $10^{-250}n$ non-hubs have at most one hub incidence, choose a plentiful set among them with a common
direction of incidence (vertices with none fit either direction) and apply Lemma~\ref{lem:frame}; condition (2)
holds since no hub is close. Otherwise, by the cost count, all but fewer than $10^{-240}n$ non-hubs have exactly
two hub incidences and residual degree $0$. If plentifully many of them have both incidences in the same direction,
use them. Otherwise discard types that are not plentiful (at most $j^2(4j+10)$ vertices). The remaining
types cannot all share one start $a$: then $a$ would send to all but $10^{-239}n$ vertices, contrary to Case I;
likewise they cannot all share one end. Take a type $(a,b)$, a type $(c,\cdot)$ with $c\ne a$, and a type
$(\cdot,f)$ with $f\ne b$; two of these differ in both coordinates, and Lemma~\ref{lem:twotypes} applies.

\subsection{A close vertex}
Let $h$ be close. If a second vertex $h'$ has fewer than $10^{-100}n$ non-neighbours, then all but $10^{-98}n$
vertices have exactly one arc to $h$, one arc to $h'$ and no other arc (count the budget: the arcs at $h,h'$ already
use $2n-2\cdot 10^{-100}n$). These vertices fall into four classes: types $(h,h')$ and $(h',h)$, and the two
same-direction classes. If a same-direction class has at least $10^{-70}n$ members, a same-direction frame works.
Otherwise, since $h$ misses at least $10^{-60}n$ out-neighbours and at least $10^{-60}n$ in-neighbours, both types
$(h,h')$ and $(h',h)$ are plentiful, and Lemma~\ref{lem:twotypes} applies. In both cases the other hubs use the same
vertices, which are not incident with them. So assume every hub other than $h$ has at least $10^{-100}n$
non-neighbours.

Partition $V\setminus\{h\}$ into $P$ (only $h\to v$), $Q$ (only $v\to h$), $B$ (both) and $Z$ (neither), with sizes
$p,q,b,z$, and put $K=Q\cup Z$ (vertices with $h\not\to v$), $L=P\cup Z$ (vertices with $v\not\to h$), $k=|K|$,
$l=|L|$. Let $F=D-h$. Since $n-1=p+q+b+z$ and the arcs at $h$ number $p+q+2b$,
\begin{equation}\label{eq:budget}
  |A(F)|\le p+q+2z-2=k+l-2 .
\end{equation}
Here $z<10^{-220}n$, and $p,q\ge 10^{-61}n$ because $h$ misses $10^{-60}n$ neighbours in each direction.

\emph{Subcase $\Delta(F)\le 10^{-200}n$.} Let $t$ be the number of vertices of $P\cup Q$ on no double of $F$.

If $t\ge z$: the doubles cover at least $p+q-t$ vertices and use at least $p+q-t$ arcs, so by \eqref{eq:budget} at
most $t+2z-2\le 3t-2$ single arcs remain, and $t\ge 1$. The $t$ vertices have total degree at most $2(3t-2)<6t$ in $F$, so some vertex $v$ among them has $d_F(v)\le 5$,
and $d(v)\le 6$ in $D$.
Swap $v$ and $h$. The pair $\{h,v\}$ carries a single arc, which is reversed, so no conflict. For an out-neighbour
$w$ of $v$ in $F$, the arc $v\to w$ goes to $h\to\sigma(w)$, so $\sigma(w)\in K$; for an in-neighbour, $\sigma(w)\in
L$; and dually the columns in $N_F(v)$ need preimages in $K$ or $L$. Since $v$ is on no double, each requirement
names one of $K,L$, each of size at least $10^{-61}n$. Besides that requirement, such a vertex $w$ is constrained
only through the pair $h\mapsto v$ or $v\mapsto h$ with $w$ adjacent to $h$, which forbids at most $d(v)\le 6$
further cells, so it has at least $10^{-61}n-8\ge 10^{-62}n$ allowed partners. Every other row or column lies in at
most $12$ forbidden cells. These at most ten vertices have degree at most $10^{-200}n+2$ in $D$ (a neighbour may be doubled to $h$); settle them by
Lemma~\ref{lem:settle} in regime (b), after which every row and column lies in at most $10^{-198}n+12$ forbidden
cells, and complete with Lemma~\ref{lem:complete}, one part, $r\ge1/2$, $f\le 10^{-197}$, $d\le 2\cdot10^{-200}$.

If $t<z$: the vertices of $P\cup Q$ covered by doubles number more than $p+q-z$, and at most $3z$ units of the
budget remain for excess double degree, doubles ending outside $P\cup Q$, and single arcs; these spoil at most $30z$
covered vertices. So there is a double $u\leftrightarrow w$ with $u,w\in P\cup Q$ and no other arcs of $F$ at $u,w$.
Pick $z_0\in Z$ and set $\sigma=(h\,u)(w\,z_0)$ on these four vertices. The arc between $h$ and $u$ is reversed; the
arc between $h$ and $w$ goes to a pair $\{u,z_0\}$, and the double $u\leftrightarrow w$ goes to $h,z_0$, which are
nonadjacent; $z_0$ is adjacent to none of $h,u,w$. The vertices $u$ and $w$ have no neighbours outside these four,
and every rectangle forbidden by the four pairs has a side inside $N(u)\cup N(w)\subseteq\{h,u,w\}$, so no
unassigned cell is forbidden. Complete with Lemma~\ref{lem:complete}.

\emph{Subcase $\Delta(F)>10^{-200}n$.} A vertex $g$ of degree above $10^{-200}n$ in $F$ is a hub with at least
$10^{-100}n$ non-neighbours. If at least $10^{-215}n$ non-hubs have one hub incidence, residual degree at most $2$
and no residual double, a same-direction frame works (residual doubles are avoided, so the closeness of $h$ is
harmless). Otherwise this pool $\mathcal{P}$ has fewer than $10^{-215}n$ members. A non-hub of cost below $2$
either has no hub incidence, and then lies in $Z$, or has one hub incidence and residual degree at most $1$, and
then lies in $\mathcal{P}$; so fewer than $2\cdot 10^{-215}n$ non-hubs have cost below $2$. Discard all of
$\mathcal{P}$ (including its members of cost exactly $2$, which have one hub incidence and two residual single
arcs), the vertices of cost above $2$, and those in $Z$: in total cost below $10^{-210}n$. Every remaining non-hub
has cost exactly $2$, touches $h$ and either (i) has one hub incidence (at $h$) and a single residual double, or
(ii) has exactly two hub incidences and no residual arcs. Counting arcs at $g$, at least $10^{-202}n$ vertices are of
kind (ii) with $g$-incidences. Split kind (ii) into four classes by the directions of its two incidences, with
threshold $10^{-205}n$. If a same-direction class is plentiful, or both path orientations through $h$ are (giving
types $(h,c)$ and $(c',h)$ with $c,c'\ne h$, distinct starts and ends), we are done. Otherwise, after reversal, a
type $(h,g')$ with $g'\ne h$ is plentiful, while at least $10^{-63}n$ vertices of $Q$ are of kind (i). Use the type
$(h,g')$ for $x_h,y_h$, and kind-(i) vertices of $Q$ for every other hub. Then $x_h,y_h$ receive only from $h$ and
send only to $g'$, while the others send only to $h$ and receive from no hub; checking the four combinations, (1)
holds. Condition (2) concerns only the residual doubles at hubs other than $h$, which are not close.

This completes Case I.

\section{Case II: a nearly full out-neighbourhood and a nearly full in-neighbourhood}\label{sec:case2}

Suppose, after reversal, $h$ misses fewer than $10^{-60}n$ out-neighbours, and some vertex $g$ misses fewer than
$0.001n$ in-neighbours. In both subcases a vertex is \emph{ordinary} if its arcs are exactly those forced below, and
fewer than $0.02n$ vertices are not ordinary. Ordinary vertices are adjacent only to the centres. Each construction
below prescribes $\sigma$ on some rows, with the centres among them and among their images, and then
\emph{exchanges the rest}: every unprescribed non-ordinary row is sent to its own unused ordinary column, every
column not yet hit that is non-ordinary receives its own unused ordinary row, the ordinary columns used being
distinct and the ordinary rows used being distinct (one vertex may serve as a row and as a column), and the remaining rows, which are ordinary, are matched to the remaining columns, which are ordinary, in
any way. (When the prescribed part consists of fixed points and transpositions, the unused rows and columns form
the same set, and the rule can be carried out by transposing each leftover non-ordinary vertex with an ordinary
one.) Since there
are more than $0.9n$ ordinary vertices, this is always possible. An arc with no prescribed end joins two
non-ordinary vertices and goes to two ordinary vertices, which are nonadjacent. So only arcs with a prescribed end
need checking, which makes all checks below local.

\subsection{Distinct centres, $g\ne h$}
On $W_0=V\setminus\{h,g\}$ let $\mathsf{A}$ be the vertices with $h\not\to v$, $\mathsf{C}$ those with $v\not\to g$, $\mathsf{H}$ those with
$v\to h$, $\mathsf{G}$ those with $g\to v$; let $F$ be the arcs inside $W_0$ and $e$ the number of arcs between $h$ and $g$.
Counting arcs,
\begin{equation}\label{eq:budget2}
 |F|+|\mathsf{H}|+|\mathsf{G}|+e\le|\mathsf{A}|+|\mathsf{C}| .
\end{equation}
Ordinary vertices have exactly the arcs $h\to v\to g$; at most $3(|\mathsf{A}|+|\mathsf{C}|)$ vertices are not ordinary.

Put $U=\mathsf{C}\setminus(\mathsf{H}\setminus \mathsf{A})$ and $W=\mathsf{A}\setminus(\mathsf{G}\setminus \mathsf{C})$.

\begin{lemma}\label{lem:3atests}
Each of the following yields a packing.
\begin{enumerate}
\item[(T0)] $x\in U$ has out-degree $0$ in $F$: swap $h\leftrightarrow x$, swap $g$ with an ordinary vertex, exchange
the rest.
\item[(T1)] $x\in U$ has a single out-arc $x\to t$ in $F$, $t\in \mathsf{A}$, and not both $t\to x$ and $t\in \mathsf{H}$: as (T0),
fixing $t$.
\item[(T2)] $x\in U$ has a single out-arc $x\to t$ in $F$, and $y\in \mathsf{A}\setminus \mathsf{H}$, $y\ne x,t$, is not doubled to $t$
and $y\not\to x$: as (T0), transposing $t\leftrightarrow y$.
\item[(T0$'$)--(T2$'$)] the same with arcs reversed and the roles of $h,g$, $\mathsf{A},\mathsf{C}$, $\mathsf{H},\mathsf{G}$, $U,W$ interchanged.
\end{enumerate}
\end{lemma}

\begin{proof}
(T0): $x\in \mathsf{C}$, so $x\not\to g$, and if $x\in \mathsf{H}$ then $x\in \mathsf{A}$; hence the pair $\{h,x\}$ carries at most one arc
and it is reversed. The ordinary partner $o$ of $g$ has only $h\to o\to g$, and $h\to o$ goes to $x\to g$, absent.
Arcs from $h$ to ordinary vertices go to arcs from $x$, which has no out-arcs to the vertices concerned; arcs $x\to
e$ inside $F$ would go to $h\to\sigma(e)$ with $\sigma(e)$ ordinary, which is why out-degree $0$ is needed. All other
pairs involve ordinary vertices only through the centres and are checked directly.
(T1): the arc $x\to t$ goes to $h\to t$, absent as $t\in \mathsf{A}$; $t\to h$ goes to $t\to x$, and $t\to x$ goes to
$t\to h$, so these fail only if $t\to x$ and $t\in \mathsf{H}$.
(T2): $x\to t$ goes to $h\to y$, absent ($y\in \mathsf{A}$); $t\to x$ goes to $y\to h$, absent ($y\notin \mathsf{H}$); $t\to h$ goes
to $y\to x$ and $y\to x$ to $t\to h$, both excluded by $y\not\to x$; the pair $\{t,y\}$ is not a double, so its arc
is reversed. The test (T2) does not use $t\in \mathsf{A}$.
\end{proof}

Suppose all tests fail. Every tail of $U$ and head of $W$ has positive degree in $F$ (in the indicated direction),
by (T0), (T0$'$). Count one \emph{slot} per vertex of $U$ (its out-degree) and one per vertex of $W$ (its in-degree).
Let $s$ be the number of slots of degree $1$, $r=\sum(\deg-2)_+$ over slots, and $w$ the number of arc ends not
counted by any slot. Put $E_{\mathsf{H}}=\mathsf{H}\setminus(\mathsf{C}\setminus \mathsf{A})$ and $E_{\mathsf{G}}=\mathsf{G}\setminus(\mathsf{A}\setminus \mathsf{C})$. Then
$|\mathsf{C}|-|\mathsf{H}|=|U|-|E_{\mathsf{H}}|$ and $|\mathsf{A}|-|\mathsf{G}|=|W|-|E_{\mathsf{G}}|$, the slot degrees sum to $2(|U|+|W|)-s+r=2|F|-w$, and
\eqref{eq:budget2} gives
\begin{equation}\label{eq:slots}
  s\ge r+w+2(|E_{\mathsf{H}}|+|E_{\mathsf{G}}|+e).
\end{equation}
In words, the degree-one slots pay for every excess: higher slot degrees, uncounted arc ends, the exceptional
sets and arcs between the centres.
A degree-one tail $x\to t$ fails (T1) only if $t\notin \mathsf{A}$ (so its head end is uncounted) or $t\to x$ with $t\in \mathsf{H}$;
in the latter case either $t\notin W$ (head uncounted) or $t\in \mathsf{H}\cap W\subseteq E_{\mathsf{H}}$. Charge the tail to the
uncounted end in the first cases and to the in-degree of $t$ in the last, which is at most $(\din_F(t)-2)_++2$.
Charge degree-one heads dually. The charges use distinct resources, so equality holds in \eqref{eq:slots}, $e=0$, and
every resource is used. Hence every uncounted end is opposite a degree-one slot; every $t\in E_{\mathsf{H}}$ lies in $W$ with
in-degree at least $2$, all its in-arcs coming from degree-one tails doubled to $t$; dually for $E_{\mathsf{G}}$; and no other
slot has degree above $2$.

For $t\in E_{\mathsf{H}}$, each such tail $x$ lies in $U\cap W\subseteq \mathsf{A}\cap \mathsf{C}$ and in neither $\mathsf{H}$ nor $\mathsf{G}$: the arc $t\to x$
has a counted head since $t$ sends at least two arcs; $x\in \mathsf{G}$ would make $x\in E_{\mathsf{G}}$ with out-degree at least $2$;
$x\in \mathsf{H}$ would make $x\in E_{\mathsf{H}}$ with all in-arcs from degree-one tails, but $t$ is not one.

\emph{If some $t\in E_{\mathsf{H}}$ lies outside $\mathsf{C}$}, the tails of its out-arcs are uncounted, so each double neighbour $x$ of
$t$ has in-degree $1$. Let $X$ be the set of these $x$. Every $y\in \mathsf{A}\setminus \mathsf{H}$ lies in $X$: otherwise $y$ is not
doubled to $t$ (all in-arcs of $t$ come from $X$) and $y\not\to x$ (the only in-arc of $x$ is from $t$), and (T2)
applies. Dually every $y\in \mathsf{C}\setminus \mathsf{G}$ lies in $X$, by (T2$'$) applied to the degree-one head $x$ with in-arc
$t\to x$. We check (T2$'$) directly, since here $t\notin \mathsf{C}$: with $\sigma(g)=x$, $\sigma(x)=g$, $\sigma(t)=y$,
$\sigma(y)=t$, $h$ swapped with an ordinary vertex and the rest exchanged, the arcs $t\to x$, $x\to t$ go to
$y\to g$, $g\to y$, absent as $y\in \mathsf{C}\setminus \mathsf{G}$; $t\to g$ goes to $y\to x$, absent; arcs at $g$ go to arcs at $x$,
whose only neighbour is $t=\sigma^{-1}(y)$, and $y\to g$, $g\to y$ are absent; the pair $\{t,y\}$ is not a double;
the remaining checks are as in Lemma~\ref{lem:3atests}. Now any further vertex of $E_{\mathsf{H}}\cup E_{\mathsf{G}}$ would need double
neighbours in $\mathsf{A}\cap \mathsf{C}\setminus(\mathsf{H}\cup \mathsf{G})\subseteq X$, which are all used at $t$; so $E_{\mathsf{H}}=\{t\}$ and $E_{\mathsf{G}}=\varnothing$.
It follows that $\mathsf{C}=X$, $\mathsf{H}=\{t\}$, $\mathsf{A}=X\cup\{t\}$ and $\mathsf{G}=\varnothing$ (using $t\in W$), and by \eqref{eq:budget2}
the doubles $t\leftrightarrow X$ are all of $F$. The cycle $h\mapsto g\mapsto t\mapsto h$, fixing all else, packs
$D$: ordinary arcs $h\to v\to g$ go to $g\to v\to t$, absent; $t\leftrightarrow x$ goes to $h\leftrightarrow x$,
absent as $x\in \mathsf{A}\setminus \mathsf{H}$; $t\to h$ and $t\to g$ go to $h\to g$ and $h\to t$, absent.

\emph{Otherwise} $\mathsf{H}\subseteq \mathsf{C}$ and dually $\mathsf{G}\subseteq \mathsf{A}$. Then no arc of $F$ lies inside $\mathsf{H}\cup \mathsf{G}$: a vertex of
$E_{\mathsf{H}}\cup E_{\mathsf{G}}$ has arcs only to free vertices (in-arcs from its doubled tails, and out-degree either exactly $2$ into
the same vertices or it is itself in $E_{\mathsf{G}}$); vertices of $(\mathsf{H}\cup \mathsf{G})\setminus(E_{\mathsf{H}}\cup E_{\mathsf{G}})$ lie in no slot, and an arc
between two of them would have two uncounted ends, impossible. Swap $h\leftrightarrow g$, fix $\mathsf{H}\cup \mathsf{G}$ and exchange
the rest. For $u\in \mathsf{H}$ the arc $u\to h$ goes to $u\to g$, absent as $\mathsf{H}\subseteq \mathsf{C}$; an arc $h\to u$ would go to
$g\to u$, but $g\to u$ means $u\in \mathsf{G}\subseteq \mathsf{A}$, so $h\not\to u$; dually for $\mathsf{G}$. Ordinary vertices and the
exchanged ones are checked as before, and $e=0$.

\subsection{One centre, $g=h$}
Now $h$ misses fewer than $10^{-60}n$ out-neighbours and fewer than $0.001n$ in-neighbours. Use $P,Q,B,Z,K,L,F$ from
Section~\ref{sec:case1}; ordinary vertices are the isolated vertices of $F$ in $B$, and at most $k+l+2|A(F)|$
vertices are not ordinary. By reversal assume $k\le l$.

\emph{If $k=0$}, then $|A(F)|\le p-2$ by \eqref{eq:budget}. A vertex of $P$ is ruled out if it has an out-arc in $F$
or an in-arc from $B$; each arc rules out at most one vertex, so some $u\in P$ survives. Swap $u\leftrightarrow h$,
permute $P\setminus\{u\}$ by a packing of its induced digraph (it has $p-1$ vertices and at most $p-2$ arcs, so a
random permutation has fewer than one conflict in expectation), and exchange the non-ordinary vertices of $B$. The
in-neighbours of $u$ lie in $P\cup\{h\}$, which is what the swap requires.

\emph{If $k\ge 1$}, give $P,Q$ weight $2$, $Z$ weight $4$ and $B$ weight $0$; by \eqref{eq:budget} the sum of weight
minus degree in $F$ is at least $4$. A vertex of positive weight isolated in $F$ can be swapped with $h$. If
$x\in P\cup Q$ has a single arc $x\to w$ in $F$, swap $x\leftrightarrow h$ and either fix $w$ (if $w\in K$) or
transpose $w$ with some $y\in K\setminus\{x\}$ not doubled to $w$: the arc $x\to w$ goes to $h\to\sigma(w)$ with
$\sigma(w)\in K$; $h\to w$ (when $w\notin K$) goes to $x\to y$, absent; $w\to h$, $y\to h$ go to $y\to x$, $w\to x$,
absent since $x$ has no other arc. In-leaves are dual with $L$. So a failing leaf has its neighbour outside the
required set ($K$ or $L$) and doubled to every other member of that set. Charge each failing leaf's unit to its
neighbour: if the required set has a member other than the leaf, the neighbour has weight at most $2$ and degree at
least (number of leaves charged) $+2$. If the required set is exactly the leaf, then since $k\le l$ it is $K=\{x\}$
with $x\in Q$, so $z=0$; with both sets singletons $|A(F)|=0$ and an isolated vertex exists; with only $K$ a
singleton the total positive part is at most $1+2-1<4$. In every remaining case the surplus of at least $4$ comes
from vertices of $Z$ of degree at most $3$.

For $x\in Z$ set $\sigma(h)=x$ and $\sigma(o)=h$ for an ordinary $o$, and give the $F$-neighbours $c$ of $x$
distinct preimages $z_c\in Z$ (possibly $x$ itself) such that no arc among the $z_c$ goes to an arc among the
neighbours; then exchange the rest. This packs $D$. The prescribed rows are $h$, $o$ and the $z_c$, and the
prescribed columns $x$, $h$ and $N_F(x)$. The double $o\leftrightarrow h$ goes to the pair $\{h,x\}$, which is
nonadjacent as $x\in Z$; the $z_c$ lie in $Z$, so they are adjacent neither to $h$ nor to $o$; arcs among the
$z_c$ are safe by choice. An arc between $h$ and an unprescribed row $w$ goes to a pair $\{x,\sigma(w)\}$, where
$\sigma(w)$ is an unused column: either ordinary, hence not adjacent to $x$, or non-ordinary and outside
$N_F(x)\cup\{h\}$, hence again not adjacent to $x$. An arc between some $z_c$ and an unprescribed row $w$ has $w$
non-ordinary, as ordinary vertices are adjacent only to $h$; it goes to $\{c,\sigma(w)\}$ with $\sigma(w)$
ordinary and $c\ne h$, which is not an arc. The row $o$ has no arc other than its double with $h$. So it suffices
to find the preimages $z_c$. If $Z$ has a vertex $x$ of degree $0$ or
$1$, take it: it has at most one neighbour, which can take any vertex of $Z$ as its preimage, and a single preimage
carries no arc. Suppose its minimum degree is $2$; since $\sum_{v\in Z}(4-d(v))\ge 4$, $Z$ has at least two vertices. Take $x$ of
degree $2$. If $x$ lies on a double, it has one neighbour and needs one preimage. Otherwise its two neighbours can
take any nonadjacent pair of $Z$ as preimages. If no such pair exists, $Z$ is a clique (ignoring directions). A
clique on $5$ or more vertices has all degrees at least $4$, and one on $4$ vertices with a vertex of degree $2$ is
impossible, since all its degrees are at least $3$ and surplus $4$ then forces them to equal $3$; so $|Z|\in\{2,3\}$.
Two preimages placed on a single arc $z_1\to z_2$ of $Z$ avoid conflict if the two neighbours are joined by at most a
single arc and we order the preimages so that $z_1\to z_2$ goes to the reverse of that arc.
If $|Z|=2$, surplus $4$ forces both degrees to equal $2$. If the pair is a double, $x$ has one neighbour. If it is
single, each vertex has one outside neighbour; the outside neighbour $c$ of $x$ and the other $Z$-vertex $x'$ are
joined by at most a single arc, because $x'$ has degree $2$ and already uses one incidence on $x$; so the single arc
of $Z$ serves. If $|Z|=3$ the degrees sum to at most $8$. With no double inside $Z$, the neighbours of $x$ are the
other two vertices of $Z$, joined by a single arc, and another single arc of $Z$ serves. With a double
$a\leftrightarrow b$ inside $Z$ and third vertex $c$, the degrees are $3,3,2$ with $c$ of degree $2$; take instead the
centre $a$, whose neighbours $b,c$ are joined by a single arc, and use the single arc between $a$ and $c$. If the minimum degree of $Z$ is $3$, then $Z$ has at least four vertices of degree $3$, and an
exhaustive check over all digraphs on four such vertices, all positions of their outside neighbours and all arcs
among the neighbours of a centre (program \texttt{indep\_finite.py}, part B: $1230$ configurations, none failing;
$38$ fail when preimages are restricted to three vertices) shows that some centre $x$ among the four always works.

\section{Case III: only one direction nearly full}\label{sec:case3}

Now $h$ misses $k<10^{-60}n$ out-neighbours and every vertex misses at least $0.001n$ in-neighbours, so
$p>0.0009n$. Degrees and neighbourhoods refer to $F=D-h$ unless stated. Let $S=P\cup Q\cup Z$.

\emph{Many sinks.} If $P$ contains at least $10^{-40}n$ sinks of $F$, choose hubs of $D$ by Lemma~\ref{lem:gap} and
transpose each hub with its own sink in $P$ of degree at most $M$, the sinks having disjoint closed neighbourhoods off
the hubs. Sinks of $F$ in $P$ have no out-arcs in $D$, so the assignment has no conflict, and the in-neighbours of a
sink $s$ paired with hub $i$ need partners outside $\Nin(i)$, of which there are at least $0.001n$. Settle and
complete as before.

Otherwise $S$ has fewer than $2\cdot 10^{-40}n$ sinks, and by \eqref{eq:budget}
\begin{equation}\label{eq:E}
 E:=\sum_{v\in S}(\dout(v)-1)_++\sum_{v\in B}\dout(v)\le z-2+\#\{\text{sinks of }S\}<10^{-39}n.
\end{equation}
Thus $E$ measures how far $S$ and $B$ are from sending exactly one arc per vertex of $S$ and none from $B$. So any
$a$ vertices send at most $a+E$ arcs, and vertices of out-degree at least $2$ send at most $2E$ in all.

\subsection{Three sufficient choices}
\begin{enumerate}
\item A sink $u\in S$ with $\din(u)\le 0.6p$: swap $h\leftrightarrow u$.
\item $t\in K$ with $10^{-20}n\le\din(t)\le 0.499n$, and $u\in P$ whose only out-arc is $u\to t$, of degree at most
$M$, with $t\not\to u$ and no in-neighbour of out-degree above $1$: swap $h\leftrightarrow u$ and fix $t$. (Such $u$
exists: at most $E+k$ arcs enter $t$ from outside $P$, and the exclusions cost at most $4E+1+4n/M$.)
\item $t\in K$ with $\din(t)<10^{-20}n$, and $u\in P$ of degree at most $M$ whose only out-arc is $u\to a$, with no
in-neighbour of out-degree above $1$ and $t\not\to u$, where $a,t$ are not doubled and $a\to u$ implies $t\in Z$:
swap $h\leftrightarrow u$ and transpose $a\leftrightarrow t$ (fix it if $a=t$).
\end{enumerate}
Each is conflict-free on its assigned vertices. In (3), $u\to a$ goes to $h\to t$, absent since $t\in K$; $a\to u$
goes to $t\to h$, absent if $t\in Z$; $h\to a$ goes to $u\to t$ and $a\to h$ to $t\to u$, both absent; $t\to h$ goes
to $a\to u$, so it matters only when $t\in Q$, and then $a\not\to u$; the pair $\{a,t\}$ is not a double.

\begin{lemma}\label{lem:case3complete}
Each of the three choices extends to a packing of $D$.
\end{lemma}

\begin{proof}
Every prescription below is a fixed point or a transposition, so the unassigned rows and columns always form one
set $V'$ and the forbidden cells are closed under transposing. The swaps forbid the following, together with
transposes; we call the first rectangle in each choice, with its transpose, the \emph{choice rectangle} $\Gamma$.
Choice 1: $I\times T$ with $I=\Nin(u)$, $T=B\cup Q$;
here $|I|\le 0.6p$, $|I\cap T|\le E+k$, and at least $0.4p-1$ vertices lie outside $I\cup T$. Choice 2: $I\times I$
with $I=\Nin(t)$. Choice 3: $I\times T$ with $I=\Nin(t)$, $T=\Nin(a)$, $|I|<10^{-20}n$, $|T|<0.999n$. In choices 2
and 3 each member of $U=\Nin(u)$ needs partner in $L$; $|U|\le M$ and $U\cap I=\varnothing$ since members of $U$ send
only one arc; in choice 1 put $U=\varnothing$. The fixed point or transposition adds an out-neighbourhood rectangle with sides at most $1+E$. No
other cells are forbidden: in choice 1 the vertex $u$ has no out-neighbour other than $h$, and in choices 2 and 3
its only out-neighbour is assigned.

Choose hubs of $D$ minus the at most four assigned vertices by Lemma~\ref{lem:gap}; non-hubs then have degree at
most $\beta+8\le2\beta$ in $D$ (each deleted vertex contributes at most two arcs). Transpose each hub with a low partner, the partners
pairwise nonadjacent with disjoint closed neighbourhoods off the hubs, avoiding $U$, the out-neighbours of all hubs,
of $U$, of $I$ (and of $T$ in choice 1), and the out-neighbourhood sides above. This costs less than $10^{-18}n$,
since members of $I$ already send an arc to an assigned vertex and so send at most $E$ further arcs, and $B\cup Q$
sends at most $E+k$. In choice 1 take partners outside $I\cup T$. In choice 2 take a partner in $P$ for a hub in $U$
and outside $I$ otherwise. In choice 3 take partners outside $I$, also outside $T$ for a hub in $I$, and in $P$ for
a hub in $U$ (never both, as $U\cap I=\varnothing$). These pools have at least $10^{-5}n$ members, and the rules keep
every rectangle above. No hub sends to its or any partner, so the transpositions are conflict-free (partners are
independent, and an arc between a hub and a partner points into the hub). Each partner $x$ of a hub $i$ makes the
vertices of $\Nin(x)$ need partners outside $\Nin(i)$; these vertices lie outside $U$, $I$ (and $T$ in
choice 1), and in choice 3, if in $T$, need also avoid $I$; so each has at least $0.0005n$ allowed partners. The
out-neighbourhood rectangles of the transpositions add at most $J+E+JM$ cells to any row or column, since all hubs
together send at most $j+E$ arcs.

Let $X=(U\cup\{\text{in-neighbours of partners}\})\cap V'$, where $V'$ is the current set of unassigned vertices. Then $|X|\le
M+jM$, its members are non-hubs, and each has at least $0.0005n$ allowed partners. Settle $X$ by
Lemma~\ref{lem:settle} in its symmetric form, in regime (a) with $s=2|X|$. The lemma keeps every cell already
forbidden, $\Gamma$ included, and adds fewer than $10^{-1500}n$ cells to any row or column. After this, every
unassigned row and column lies in at most $2(1+E)+J+E+JM+10^{-1500}n<10^{-38}n$ forbidden cells outside $\Gamma$: the
large in-neighbourhood rectangles of the swaps and of the hub transpositions had their large sides opposite $U$ or
opposite the in-neighbours of partners, all of which are now assigned. Let $\Phi$ be the set of forbidden cells
outside $\Gamma$, and put $m_0=\lceil 10^{-5}n\rceil$. The partition of $V'$ below keeps $\Gamma$ out of every
$R_i\times C_i$, so Lemma~\ref{lem:complete} with $\Phi$, $r=10^{-5}$, $f\le 10^{-29}$ and $d\le 10^{-2000}$
finishes. In each case every row part is matched to a column part of the same size, and rows and columns are both
partitioned completely. From here on $I$ and $T$ stand for $I\cap V'$ and $T\cap V'$; assigned vertices, such as $u$
(which lies in $\Nin(a)$ in choice 3), play no further part.

In choice 2, where $\Gamma=I\times I$ on $V'$, write $V'$ as a disjoint union $X_1\cup Y_1\cup W_1$ with
$X_1\supseteq I\cap V'$, $Y_1\cap I=\varnothing$ and $|X_1|=|Y_1|=\max(|I\cap V'|,m_0)$. This is possible and leaves
$|W_1|\ge 0.001n$, because $2|I|\le 0.998n$. Match rows $X_1$ to columns $Y_1$, rows $Y_1$ to columns $X_1$, and
rows $W_1$ to columns $W_1$. A row of $I$ lies in $X_1$ and goes into $Y_1$, which misses $I$.

In choices 1 and 3, where $\Gamma=(I\times T)\cup(T\times I)$, let $N_0=V'\setminus(I\cup T)$. Then $|I\cap T|<m_0$
(it is at most $E+k$ in choice 1 and below $10^{-20}n$ in choice 3) and $|N_0|\ge 0.0003n>4m_0$ (in choice 3
because $a$ misses at least $0.001n$ in-neighbours and $|I|<10^{-20}n$). Take disjoint sets $N_1,N_2,N_3\subseteq
N_0$ and put
\[
P_1=(I\cap T)\cup N_1,\quad P_2=N_2,\quad P_3=(I\setminus T)\cup N_3,\quad
P_4=V'\setminus(P_1\cup P_2\cup P_3),
\]
with $|P_1|=|P_2|=m_0$ and $|N_3|=m_0$. Then $P_4\supseteq T\setminus I$, $P_4\setminus(T\setminus I)\subseteq
N_0$, and $|P_4|\ge m_0$ since $N_0$ has more than $4m_0$ members. Match rows $P_1$ to columns $P_2$, rows $P_2$ to
columns $P_1$, rows $P_3$ to columns $P_3$ and rows $P_4$ to columns $P_4$. A row of $I\cap T$ goes into
$N_2\subseteq N_0$; a row of $I\setminus T$ goes into $(I\setminus T)\cup N_3$, which misses $T$; a row of
$T\setminus I$ goes into $(T\setminus I)\cup N_0$, which misses $I$; rows of $N_0$ are unrestricted by $\Gamma$.
\end{proof}

\subsection{Finding a choice}
Suppose no choice is available. Two sinks of $S$ with in-degree above $0.6p$ would exceed \eqref{eq:budget}, so $S$
has at most one sink.

\emph{One sink $g$.} Then $z\ge 1$ by \eqref{eq:E}. After $g$, the budget leaves at most $0.4p+3k$ arcs, so every
$t\in K\setminus\{g\}$ has in-degree below $0.499n$, hence below $10^{-20}n$. If such $t$ exists, choice 3 applies with
$a=g$ and a typical $u\in P$ sending to $g$ (more than $0.6p-E-k$ candidates, minus at most $4E+1+4n/M$ exclusions);
$g$ is a sink, so not doubled to $t$ and $g\not\to u$. Otherwise $K=Z=\{g\}$, $q=0$, $E=0$: every vertex of $P$ sends
exactly one arc, $B$ sends none, and more than $0.6p$ vertices of $P$ send to $g$. Swap $g\leftrightarrow h$, fix
$B$, and permute $P$ so that every vertex not sending to $g$ goes to one that does (possible by the strict majority).
An arc $v\to w$ with $v\in P$, $w\ne g$, goes to an arc from $\sigma(v)$, whose only out-arc ends at
$g=\sigma(h)$, and $w\ne h$. Arcs at $h$ go to arcs at the sink $g$, and $v\to g$ goes to $\sigma(v)\to h$, absent.

\emph{No sink.} Then $z\ge 2$ and $E\le z-2$. Members of $Z$ with in-degree above $0.499n$ are \emph{large}; the others
have in-degree below $10^{-20}n$. There are at most two large members.

\emph{Two large members $t,g$}, with $\din(t)\le\din(g)$. Fewer than $0.003n$ arcs avoid both, so all but $0.01n$
vertices other than $h,t,g$ are \emph{pure}: in $P$, of in-degree $0$, sending exactly one arc, to $t$ or to $g$.
Each kind has more than $0.48n$ members. If $\din(t)>(n-1)/2$, then by $|A(F)|\le n-1-b+z-2$ fewer than $z-2$ arcs
miss both $t$ and $g$, so one of the $z-2$ small members of $Z$ has in-degree $0$, and choice 3 applies with it and a
pure sender. Otherwise take a pure $u$ sending to $t$, swap $h\leftrightarrow u$ and fix $t$. Let $I$ be the other
in-neighbours of $t$; then $2|I|\le n-3$. Transpose every non-pure vertex of $I$ with a pure vertex outside $I$, every
non-pure vertex outside $I$ with a pure vertex of $I$, and the remaining members of $I$ with vertices outside $I$;
fix the rest. Then $\sigma(I)\cap I=\varnothing$ and every non-pure vertex goes to a pure one. Every arc of $F$ other
than those into $t$ has a non-pure head (pure vertices have in-degree $0$), whose image has in-degree $0$; arcs into
$t$ are handled by $I$; and arcs at $h,u$ go to arcs at $u,h$, where $u$ has no in-arc in $F$ and only the out-arc to
the fixed $t\in Z$.

\emph{At most one large member.} Take a typical $u\in P$, excluding vertices of degree above $M$, multiple senders,
vertices hit by multiple senders and vertices hit by $Z$ (in total at most $4n/M+4E+z$). Choice 3 with any small
$t\in Z$ not doubled to the successor $a$ of $u$ (and $t=a$ is allowed) fails only if $a$ is doubled to every small
member of $Z$, and $a$ is not itself small. If all members of $Z$ are small this needs out-degree $z>z-1\ge 1+E$,
impossible. If one, $g$, is large, a common successor uses the whole excess $z-2$ (for $z=2$ the single small member
sends one arc), so all typical $u$ share one successor, which receives at least $p-10^{-30}n$ arcs and so must be
$g$ by the budget. Then $g$ sends exactly to $Z\setminus\{g\}$, every other vertex of $S$ sends exactly one arc, and
$B$ sends nothing. If $Q\ne\varnothing$, a member of $Q$ has small in-degree and serves as $t$ in choice 3 with
$a=g$ and a typical sender to $g$ avoiding its out-neighbour. Otherwise swap $h\leftrightarrow g$, fix
$B\cup(Z\setminus\{g\})$ and permute $P$ sending non-senders to $g$ into senders, as before; the doubles between $g$
and $Z\setminus\{g\}$ go to pairs at $h$ and $Z$, which are nonadjacent.

This completes Case III and the proof of Theorem~\ref{thm:main}: every digraph falls, after reversal, into Case I
(no vertex misses fewer than $10^{-60}n$ neighbours in a direction), Case II (some vertex does, and some in-degree
misses fewer than $0.001n$) or Case III. \qed

\section{Small orders}\label{sec:census}

\begin{proof}[Proof of Theorem~\ref{thm:census}]
Lemma~\ref{lem:sharp} gives $f_D(n)\le 2n-4$. For the reverse inequality it suffices to treat digraphs with exactly
$2n-4$ arcs. We generated them up to isomorphism with \texttt{nauty} (\texttt{geng} for the underlying graphs,
\texttt{directg -e$m$} for the orientations with $m=2n-4$ arcs) and tested each with a backtracking search for a
packing permutation. Table~\ref{tab:census} lists the counts; the second column agrees with the number of digraphs
of order $n$ with $2n-4$ arcs in OEIS A052283~\cite{OEIS}, and the $n=9$ total with \texttt{geng 9 | directg -e14
-u}. An independent program, written without \texttt{nauty} and sharing no code with ours, works differently: it
enumerates the underlying undirected graphs up to isomorphism, and for each of them every choice of doubled edges
and every orientation of the remaining edges, weighting each such labelled configuration by the orbit size of its
undirected graph. It tests each configuration on one labelled representative of its undirected graph's class; the
weights account for every labelled digraph, and the weighted totals equal $\binom{n(n-1)}{2n-4}$ for every $n\le 9$. It also found every digraph self-packable and the
same fixed-point-free exceptions.
\end{proof}

\begin{table}[ht]
\centering
\begin{tabular}{rrrr}
\toprule
$n$ & digraphs with $2n-4$ arcs & not self-packable & no fixed-point-free packing\\
\midrule
4 & 27 & 0 & 0\\
5 & 379 & 0 & 19\\
6 & 8\,951 & 0 & 3\\
7 & 313\,312 & 0 & 0\\
8 & 14\,685\,445 & 0 & 0\\
9 & 868\,807\,131 & 0 & 0\\
\bottomrule
\end{tabular}
\caption{Digraphs of order $n$ with $2n-4$ arcs, up to isomorphism.}\label{tab:census}
\end{table}

\begin{remark}
The last column shows that the natural strengthening ``a fixed-point-free packing exists'' fails at $n=5$ and $6$,
though it holds for $7\le n\le 9$. The proof of Theorem~\ref{thm:main} uses fixed points, and allowing them is
what makes the case analysis close.
\end{remark}

\section*{Data and code availability}
The census programs, the independent census, the finite checks of Lemma~\ref{lem:twotypes} and Section~\ref{sec:case2},
their mutation tests and all outputs are archived at Zenodo, doi:10.5281/zenodo.25541514, and are in the
repository \url{https://github.com/jvvk/mathematics}, folder \texttt{self-packing-digraphs},
tag \texttt{self-packing-digraphs-v1}.

\section*{Use of AI}
This work was carried out with AI systems, which originated the mathematics; we record what each did. The proof of
Theorem~\ref{thm:main} was found by OpenAI Codex (model gpt-6.3-astra, codex-cli 0.177.3), given the problem, the known results and our computations, with no
suggested approach. Claude (Anthropic, Claude Opus 5.5) checked every step of that proof by hand, rewrote the finite checks
independently with mutation tests, ran the computation of Theorem~\ref{thm:census} (which Codex reproduced with its
own generator), and drafted this text. A referee review by Codex of an earlier draft found two errors introduced
in Claude's rewrite, several gaps in exposition and missing references, which were then corrected; a second Codex
review checked the corrections. The author
directed the work and is responsible for the result.


\begin{thebibliography}{9}
\bibitem{GZ10} A.~G\"orlich and A.~\.Zak, On packable digraphs, \emph{SIAM J. Discrete Math.} \textbf{24} (2010),
552--557. doi:10.1137/090748056.
\bibitem{BS} D.~Burns and S.~Schuster, Every $(p,p-2)$ graph is contained in its complement,
\emph{J. Graph Theory} \textbf{1} (1977), 277--279. doi:10.1002/jgt.3190010308.
\bibitem{SS} N.~Sauer and J.~Spencer, Edge disjoint placement of graphs, \emph{J. Combin. Theory Ser. B}
\textbf{25} (1978), 295--302. doi:10.1016/0095-8956(78)90005-9.
\bibitem{GPWZ} A.~G\"orlich, M.~Pil\'sniak, M.~Wo\'zniak and I.~A.~Zio\l{}o, Fixed-point-free embeddings of digraphs with
small size, \emph{Discrete Math.} \textbf{307} (2007), 1332--1340. doi:10.1016/j.disc.2005.11.070.
\bibitem{BW} A.~Benhocine and A.~P.~Wojda, On self-complementation, \emph{J. Graph Theory} \textbf{9} (1985),
335--341. doi:10.1002/jgt.3190090305.
\bibitem{ZW} Z.~Zhang and X.~Wei, Embeddability of a class of digraphs (in Chinese), \emph{J. Shaanxi Normal Univ.
(Nat. Sci. Ed.)} \textbf{28}(4) (2000), 19--22.
\bibitem{Wo} M.~Wo\'zniak, Packing of graphs, \emph{Dissertationes Math.} \textbf{362} (1997).
\bibitem{DDSWY} X.~Dai, W.~Deng, Y.~Shi, T.~Wu and Y.~Yang, Self-complementary completions on six vertices,
arXiv:2609.20231, 2026. \url{https://arxiv.org/abs/2609.20231}.
\bibitem{CZ} M.~Cisi\'nski and A.~\.Zak, Further progress on Wojda's conjecture, arXiv:2601.13085, 2026.
\url{https://arxiv.org/abs/2601.13085}.
\bibitem{CZ2} M.~Cisi\'nski and A.~\.Zak, A solution to Wojda's conjecture on digraph packing,
arXiv:2612.18481, 2026. \url{https://arxiv.org/abs/2612.18481}.
\bibitem{Z14} A.~\.Zak, On embedding graphs with bounded sum of size and maximum degree, \emph{Discrete Math.}
\textbf{329} (2014), 12--18. doi:10.1016/j.disc.2014.04.001. Statement numbers cited here follow the author's
manuscript of 19 March 2014, \url{https://home.agh.edu.pl/~zakandrz/Publikacje/size_maxdegree.pdf}, accessed
22 December 2026.
\bibitem{LS} L.~Lu and L.~A.~Sz\'ekely, Using Lov\'asz local lemma in the space of random injections,
\emph{Electron. J. Combin.} \textbf{14} (2007), R63. doi:10.37236/981.
\bibitem{KSV} N.~Kam\v{c}ev, B.~Sudakov and J.~Volec, Bounded colorings of multipartite graphs and hypergraphs,
\emph{European J. Combin.} \textbf{66} (2017), 235--249. doi:10.1016/j.ejc.2017.06.023.
\bibitem{MO} Alice J., Smallest set of couples in $[n]$ stable by permutations, MathOverflow question 266367,
2017. \url{https://mathoverflow.net/q/266367}, accessed 22 December 2026.
\bibitem{MSE} Embedding a directed graph in its complement, Mathematics Stack Exchange question 4972783, 2024.
\url{https://math.stackexchange.com/q/4972783}, accessed 22 December 2026.
\bibitem{OEIS} OEIS Foundation, The On-Line Encyclopedia of Integer Sequences, sequence A052283.
\url{https://oeis.org/A052283}, accessed 22 December 2026.
\end{thebibliography}
\end{document}